\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{booktabs,enumitem,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{20,48,76}
\definecolor{sea}{RGB}{0,99,101}
\definecolor{rust}{RGB}{163,64,41}
\definecolor{bluearc}{RGB}{31,86,150}
\definecolor{slate}{RGB}{74,96,115}
\newcommand{\papername}{A Deterministic Algorithm for Bipartite Exact Matching via Hierarchical Fractional Cycle Packing}
\newcommand{\byline}{Yuya Ryuzaki}
\usepackage[unicode,pdfdisplaydoctitle=true,bookmarksnumbered=true,colorlinks=true,
  linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={\papername},pdfauthor={\byline},
 pdfsubject={Deterministic algorithms for bipartite Exact Matching},
 pdfkeywords={Exact Matching, perfect matching width, fractional cycle packing, directed cuts}}
\title{\papername}
\author{\byline}
\date{December 21, 2026}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -.8ex minus -.3ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.4ex plus -.6ex minus -.25ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{statement}{8pt plus 2pt}{8pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\setlist[enumerate]{leftmargin=1.85em,itemsep=3pt,topsep=5pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newcommand{\TT}{\mathcal T}
\newcommand{\XX}{\mathcal X}
\newcommand{\BB}{\mathcal B}
\newcommand{\SSS}{\mathcal S}

\newcommand{\RR}{\mathcal R}
\newcommand{\one}{\mathbf 1}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\pmw}{\operatorname{pmw}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:\detokenize{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\ruleline}{\par\noindent{\color{ink!45}\rule{\linewidth}{.45pt}}\par}
\newcommand{\heading}[1]{{\sffamily\bfseries\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.1}{21}\selectfont\bfseries\color{ink}
 \resizebox{.995\linewidth}{!}{A Deterministic Algorithm for Bipartite Exact Matching}\\[3pt]
 via Hierarchical Fractional Cycle Packing\par}
\vspace{12pt}
{\large\byline\par}
\vspace{4pt}
{\small December 21, 2026\par}
\end{center}
\begin{abstract}
In a bipartite graph on $n+n$ vertices with edges colored red or blue,
we seek a perfect matching with exactly $k$ red edges. We give a deterministic algorithm
whose running time depends on a tree of partitions of matched pairs.
At each node we measure, on the same fractional perfect matching of red mass
$k$, the flow leaving the node and the fractional cycle packing among its
children. Let $\mu$ be the maximum of their sum. For a supplied tree,
$\mu$ is polynomial-time computable, and decision and witness recovery take
$n^{O(R\log(R+1))}$ time for $R=\lceil\mu\rceil+1$, with no height or arity factor in the exponent. The proof combines directed ball cuts with a
signed dynamic program that composes the attainable costs of whole blocks.
We recover a hierarchy with $\mu=5/4$ from the graph on a family of
unbounded perfect matching width. For fixed blocks, the worst-case
number of occupied endpoints in our binary cuts is tight up to constants.
We also obtain a bound requiring no input tree. If the two smallest distinct
attainable counts are $a$ and $a+d$, the same running time holds with
$R=\lceil(k-a)/d\rceil$ for $k\ge a+d$.
\end{abstract}

\section{Introduction}\label{sec:intro}
Suppose a perfect matching uses just two edges across a cut. Once we
guess those edges and fix their endpoints, each side has an independent
matching problem. A dynamic
program can remember their endpoints and the red counts attainable in
the two parts.
For Exact Matching, one would like to charge only for crossings made by
matchings of the prescribed red count. There is an immediate difficulty
with using this idea to design an algorithm. Even deciding whether there
is a matching of that count is the problem we want to solve.

We take the maximum over \emph{fractional} perfect matchings of the prescribed
red mass. This gives a computable upper bound and allows the algorithm to
discard partial solutions without losing a target matching. A second question
arises when a block has many children. Even if each child has few occupied
endpoints, their union may have too many to enumerate at once. The key
observation is that a single directed cycle can pass through arbitrarily
many children while contributing one unit to a cycle packing. We show
how to exploit this distinction algorithmically.

\subsection{Problem and main results}\label{sec:results}
\begin{definition}[Bipartite Exact Matching]
The input is a simple bipartite graph $G=(V_L,V_R,E)$ with $|V_L|=|V_R|=n$,
a function $w:E\to\{0,1\}$ and an integer $0\le k\le n$.
Edges of weight one are red and the others are blue. A \emph{target matching}
is a perfect matching $T$ with $w(T)=\sum_{e\in T}w(e)=k$.
The task is to find one or report that none exists.
\end{definition}
We assume $n\ge2$ and that a perfect matching exists. The other cases
can be decided directly. Fix a minimum-weight perfect matching $M$,
label $V_L$ by $[n]=\{1,\ldots,n\}$, and give the right vertex $M(j)$
label $j$. Write $i\to j$ for the edge $(i,M(j))$. Thus perfect
matchings are permutations supported on the arcs, and all diagonal arcs
are present. The labels identify matched pairs even if their edges are
absent from a particular target matching.

Let $\XX_k$ consist of nonnegative matrices $X$ supported on $E$ whose
row and column sums are one and whose red mass $w\cdot X$ equals $k$.
If $\XX_k$ is empty, we can reject. Otherwise $\XX_k$ may still have no
integral point. For instance, the two perfect matchings of an alternating
red/blue four-cycle have red counts zero and two, and their average has
red mass one.

\begin{definition}[Hierarchy and packing parameter]\label{def:mu}
A \emph{hierarchy} $\TT$ is a rooted tree of subsets of $[n]$ with root
$[n]$, singleton leaves and at least two children at each internal node.
The children of $U$ partition $U$. For an internal node $U$, form a
directed multigraph $Q_U$ on its children. Each edge with endpoints in
different children gives one arc, retaining both original endpoints.
All other edges are omitted. For $X\in\XX_k$ define
\[
 q_U(X)=\sum_{i\in U,\,j\notin U} X_{ij},
 \qquad
 \nu_U(X)=\max\left\{\sum_{P}z_P:
       z_P\ge0,\ \sum_{P\ni e}z_P\le X_e\quad(e\in Q_U)\right\},
\]
where $P$ ranges over simple directed cycles of $Q_U$. Write $X(A,B)$
for the sum over all arcs with tail in $A$ and head in $B$. Put
\begin{equation}\label{eq:mu}
 \mu_U=\max_{X\in\XX_k}\bigl(q_U(X)+\nu_U(X)\bigr),
 \qquad \mu=\mu(\TT,k)=\max_{U\ \mathrm{internal}}\mu_U .
\end{equation}
\end{definition}
All parameters are relative to the chosen labeling by $M$.
The two summands in~\eqref{eq:mu} use the same $X$.
For integral $X$, the first counts left endpoints in $U$ matched outside.
There are equally many such right endpoints, by the row and column sums.

\begin{theorem}[Hierarchical composition]\label{thm:main}
For bipartite Exact Matching with a supplied hierarchy $\TT$ and
$\XX_k\ne\varnothing$, the value $\mu$ is computable in polynomial time.
With $R=\lceil\mu\rceil+1$, there is a deterministic algorithm for decision
and witness recovery in time
\[
                         n^{O(R\log(R+1))}.
\]
The exponent is independent of the height and maximum arity of $\TT$.
\end{theorem}
This is a polynomial-time guarantee when $\mu$ is bounded. A hierarchy
achieving a small value is part of the hypothesis. We do not assume a
procedure for optimizing over all trees. In \secname{sec:threshold} we
show how to select an optimal tree within a family defined by minimum
cycle costs. This family includes the two-level tree in \prop{prop:sep}.

A second bound applies directly to the graph. Suppose the two smallest
distinct attainable counts are $a$ and $a+d$. The \emph{first gap} $d$
measures the least positive change from a minimum solution. Put
$C=\ceil{(k-a)/d}$ for $k\ge a+d$.
\begin{theorem}[First gap]\label{thm:gap}
For a bipartite graph and $k\ge a+d$, decision and witness recovery
take deterministic time $n^{O(C\log(C+1))}$. Neither a hierarchy nor
the values $a,d$ need be supplied.
\end{theorem}
The minimum handles $k\le a$, and the gap excludes $a<k<a+d$.
We also detect when there is only one attainable count. Exchanging
the colors gives the analogous result from the maximum.

\subsection{Related work and scope}\label{sec:related}
Papadimitriou and Yannakakis introduced Exact Matching in
1982~\cite{PY}. Mulmuley, Vazirani and Vazirani gave a randomized
polynomial-time algorithm~\cite{MVV}. The general deterministic
polynomial-time question remains open even for bipartite graphs. A
recent preprint of Goel~\cite{Goel} derives a deterministic
$2^{n^{o(1)}}$ bound for general graphs using arithmetic circuit lower
bounds. The algorithms here are combinatorial apart from polynomial-time
linear programming and arithmetic on truncated polynomials.

El Maalouly, Steiner and Wulf~\cite{ESW} proved fixed-parameter
tractability for the bipartite independence number. El Maalouly~\cite{El}
studied a relaxation allowing an additive error of $k/2$ in the red
count while retaining a perfect matching. In work on approximation,
Ryuzaki~\cite{PTAS} uses directed balls to split a block when local search
stalls. Here we have to preserve the exact set of relevant costs. We use
two oppositely oriented balls to charge the increase in occupied endpoints
to a decrease in length. This accounting continues to work when previously
fixed edges make the crossings in the two directions unequal.

El Maalouly, Haslebacher, Taubner and Wulf~\cite{EHTW} find a matching
of the $j$th smallest distinct weight in time $n^{O(j)}$, even for
general graphs with binary-encoded integer weights. The ratio in
\thm{thm:gap} measures something different. The interval from $a+d$
to $a+2d$ can contain $d+1$ attainable integers. We exhibit such a family
in \secname{sec:gap}. With binary weights the prescribed-weight problem is
NP-hard even with $C=2$ and star packing value one
(\prop{prop:weighted}).

Another point of comparison is \emph{perfect matching width}.
Hatzel, Rabinovich and Wiederrecht~\cite{HRW} relate it to cyclewidth
in directed graphs. Giannopoulou, Kreutzer and Wiederrecht~\cite{GKW}
give a dynamic program for counting perfect matchings on a supplied
decomposition of bounded width. Keeping track of the red count in this
program is straightforward. In \secname{sec:width} we show that width
$w$ gives a hierarchy with $\mu\le3w/2$. Conversely, there are instances
of unbounded perfect matching width admitting a hierarchy of height two
with $\mu=5/4$. This persists when every edge occurs in some target
matching. We make no lower-bound claim about the time needed to solve
those particular instances.

\subsection{Proof outline}\label{sec:outline}
\step{From capacities to lengths}
A maximum packing for one fractional solution might look quite different
from that for another. In \secname{sec:certificates} LP duality gives
a single assignment of lengths to the arcs of each $Q_U$. Every cycle
has length at least a threshold $D$, and every target matching spends
at most $RD$ in total, including a charge of $D$ for each external pair
of occupied endpoints.

\step{Two levels of recursion}
Each child supplies a table of attainable costs indexed by two sets of
occupied endpoints. We state a general rule for combining these tables
in \secname{sec:local}. Within one node, we guess a few long arcs and
split the children by directed balls, keeping each child intact.
\secname{sec:cuts} bounds the depth of these splits and the number of
occupied endpoints by $O(R\log(R+1))$. A branch stops splitting when the
remaining selected arcs have total length less than $D$. For fixed blocks,
\prop{prop:boundary} shows why the logarithm in the endpoint bound can be
necessary even for cuts that are not balls.

\step{Many visits to one child}
At this point the selected arcs form an acyclic graph and can be traced
by a bounded number of paths. Remembering all earlier visits to a child
would defeat the state bound. In \secname{sec:leaf} we allow inconsistent
visits temporarily. A signed sum over the orders in which paths advance
enforces compatibility at every child, even when an unvisited child can
realize many different costs. We show why the final coefficients are
nonnegative and detect exactly the attainable costs.

\step{Putting the tables together}
\secname{sec:compose} proves the time bound and witness recovery.
A child sees only its own occupied endpoints. Reusing its answers across
calls keeps the height of the hierarchy out of the exponent.
\secname{sec:gap} applies the same local procedure to the components of the
zero-cost graph. Sections~\ref{sec:width} and~\ref{sec:limits} compare
widths and explain the role of the supplied hierarchy.
Sections~\ref{sec:cover}--\ref{sec:star} quantify the number of trees
needed in a fixed list and show that choosing lengths on a prescribed
star is NP-hard.

\section{Certifying a budget for every target matching}\label{sec:certificates}

\subsection{Making the costs nonnegative}\label{sec:cost}
We distinguish the \emph{cost} of an edge, which determines the red
count, from its \emph{length}, which controls the number of states.
Compute $M$ by minimum-cost assignment and put $a=w(M)$ and $B=k-a$.
We may assume $B>0$. In the aligned coordinates let
\[
 b_{ij}=w_{ij}-w_{ii},\qquad
 c_{ij}=b_{ij}+\pi_i-\pi_j,
\]
where $\pi$ gives shortest distances for $b$ from an extra source
with a zero-cost arc to each label. A negative cycle would improve $M$.
Thus the distances are well defined, $c$ is integral and nonnegative,
$c_{ii}=0$, and $c_{ij}=O(n)$. The row and column sums cancel the
potentials, so $c\cdot X=w\cdot X-a$ for every fractional perfect
matching. We work with $c$ and truncate all cost tables at $B\le n$.

\subsection{The role of the exterior}
The term $q_U(X)$ in~\eqref{eq:mu} also has a cycle interpretation.
Add one vertex $\bot$ for all labels outside $U$ and include the arcs
between $\bot$ and the children. Give each arc its original capacity $X_e$.
Delete all arcs internal to any one part, including the exterior (Figure~\ref{fig:outside}).
\begin{lemma}\label{lem:exterior}
For fixed $X$, the maximum fractional cycle packing in this enlarged
quotient has value $q_U(X)+\nu_U(X)$.
\end{lemma}
\begin{proof}
A simple cycle through $\bot$ uses one unit of outgoing capacity there
per unit of packing, giving the upper bound. Conversely, the capacities
form a circulation. Subtract a maximum packing avoiding $\bot$. The
residual circulation decomposes into simple cycles by successively
subtracting the minimum residual capacity on a positive cycle. Each
such cycle meets $\bot$, by maximality of the internal packing. Their
total weight is the unchanged outgoing capacity $q_U(X)$ at $\bot$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 v/.style={circle,minimum size=7mm,draw=ink,fill=white,inner sep=1pt},
 int/.style={->,line width=1.15pt,sea},ext/.style={->,line width=1.15pt,rust}]
 \filldraw[draw=ink!32,fill=sea!4,rounded corners=7pt](-.85,-.92) rectangle (6.25,1.35);
 \node[anchor=north west,font=\small\bfseries,text=ink] at (-.70,1.29) {$U$};
 \node[v] (a) at (.45,.1) {$C_1$};
 \node[v] (b) at (2.30,.83) {$C_2$};
 \node[v] (c) at (2.30,-.38) {$C_3$};
 \node[v] (d) at (4.95,.83) {$C_4$};
 \node[v,draw=rust] (o) at (7.64,.1) {$\bot$};
 \draw[int] (a)--(b); \draw[int] (b)--(c); \draw[int] (c)--(a);
 \draw[ext,dashed] (o)--(d); \draw[ext,dashed] (d)--(c);
 \draw[ext,dashed] (c) to[bend right=7] (o);
 \node[anchor=west,font=\small,text=slate] at (8.10,.1) {exterior};
\end{tikzpicture}
\caption{The internal cycle (solid) and the cycle through the exterior
(dashed) share a child. The latter consumes one unit of outward flow at
$U$ per unit of packing, regardless of how many children it visits.}
\label{fig:outside}
\end{figure}

\subsection{One choice of lengths for the entire slice}\label{sec:dual}
Fix $U$ and set $h_{ij}=\one_{\{i\in U,\ j\notin U\}}$.
Maximizing $h\cdot X+\sum_P z_P$ jointly over $X\in\XX_k$ and the
packing constraints is a linear program. Write $\lambda_e=0$ off $Q_U$.
Using $c\cdot X=B$, its dual is
\begin{equation}\label{eq:dual}
\begin{aligned}
  \text{minimize}\quad &\sum_i\alpha_i+\sum_j\beta_j+\theta B\\
  \text{subject to}\quad
    &\alpha_i+\beta_j+\theta c_e\ge h_e+\lambda_e &&(e=(i,j)\in E),\\
    &\sum_{e\in P}\lambda_e\ge1 &&(P\text{ a simple cycle in }Q_U),\\
    &\lambda_e\ge0 &&(e\in Q_U).
\end{aligned}
\end{equation}
The variables $\alpha,\beta,\theta$ are unrestricted. We may cap
$\lambda_e$ at one. For a polynomial-size formulation, introduce
$0\le y_{s,v}\le1$ for every ordered pair of children, with $y_{s,s}=0$.
For every arc $e=(u,v)$ impose
\[
       y_{s,v}\le y_{s,u}+\lambda_e\quad\text{for all }s,
       \qquad y_{v,u}+\lambda_e\ge1 .
\]
The first inequalities bound $y_{v,u}$ above by the length of each
return path from $v$ to $u$. Conversely, shortest distances truncated
at one (including unreachable pairs) satisfy the inequalities if each
cycle has length at least one. These constraints therefore replace the
cycle constraints exactly.

The primal is feasible and bounded. Strong duality and polynomial-time
rational linear programming give $\mu_U$ and an optimal $\lambda$.
Multiplying the first dual inequalities by $X_e$ and summing gives
\begin{equation}\label{eq:universal}
                 q_U(X)+\lambda\cdot X\le\mu_U
                 \qquad(X\in\XX_k).
\end{equation}
In particular the same lengths work for every target matching. Also
$\mu_U\le n$, since every packed cycle uses at least one arc and the
arcs in $q_U$ are disjoint from the packing arcs.

\subsection{Integer budgets}\label{sec:integer}
For a matching $F$, let $F[U]$ denote its edges with both labels in $U$.
At each internal node choose the threshold $D_U=n$ and lengths
$\ell^U_e=\ceil{n\lambda_e}$ on $Q_U$, extended by zero to all other
edges. All directed cycles in $Q_U$ have length at least $D_U$. Rounding
costs at most $n$ units per matching. Thus every target matching $T$
satisfies the following inequalities for $R=\ceil{\mu}+1$:
\begin{equation}\label{eq:budget}
      D_U\bigl(|U|-|T[U]|\bigr)+\ell^U(T[U])\le R D_U
      \qquad(U\text{ internal}).
\end{equation}
Here and below a length applied to a set denotes the sum over its edges.
We will prove a more general algorithmic statement.

\begin{theorem}[Specified lengths]\label{thm:budget}
Suppose $\TT$ is supplied with positive integer thresholds $D_U$, a
positive integer $R$ and nonnegative integer lengths $\ell^U$ supported
on $Q_U$. All numbers are bounded by a fixed polynomial in $n$.
Suppose each directed cycle of $Q_U$ has length at least $D_U$.
In deterministic time $n^{O(R\log(R+1))}$ one can find a perfect
matching of cost $B$ satisfying~\eqref{eq:budget} at every internal node
or report that no such matching exists.
\end{theorem}
To use this algorithm for unrestricted inputs it suffices to guarantee
that every YES instance has at least one target satisfying all the budgets
simultaneously. The construction above gives this guarantee for every
target. Hence \thm{thm:budget} implies \thm{thm:main}.

\section{Composing a block from its children}\label{sec:local}
There are two trees in the proof. A node of the supplied hierarchy
$\TT$ calls a local algorithm on its children. The local algorithm
searches for a binary tree of cuts, each of which puts every child on
one side in its entirety. A leaf of this second tree may still contain
many children of the first.

\subsection{What a parent needs to know}
For a node $U$, specify sets $I,J\subseteq U$ of occupied left and
right labels. They need not coincide. A \emph{completion} is a matching
$F$ covering exactly the left labels $U\setminus I$ and the right labels
$U\setminus J$. Its table entry is
\begin{equation}\label{eq:support}
 \SSS_U(I,J)=
 \bigl\{c(F):\ c(F)\le B,\ F\text{ is a completion obeying the budgets at and below }U\bigr\},
\end{equation}
where at every internal node
$W\subseteq U$ we require
\[
             D_W\bigl(|W|-|F[W]|\bigr)+\ell^W(F[W])\le RD_W .
\]
The endpoints left uncovered inside $W$ by $F[W]$ are precisely
those occupied from outside $W$, irrespective of the identities of
their partners. The expression uses only $F[W]$. This is why no history
above $U$ has to be stored.

The entry is empty if $|I|\ne|J|$ or $|I|>R$. At a singleton it is
$\{0\}$ if both endpoints are free or both are occupied, using the
diagonal or the empty matching, respectively. At every node
\begin{equation}\label{eq:unit}
                       0\in\SSS_U(\varnothing,\varnothing),
\end{equation}
since the diagonal alone has cost and budget consumption zero.

\subsection{A local problem with given tables}\label{sec:onelevel}
Fix a set $U$ of matched pairs, partitioned into blocks $\BB$.
Each block $C$ supplies a table $\SSS_C$ of costs of internal
completions for each pair of occupied sets. Assume that the entries
contain exactly the costs allowed by the internal restrictions of $C$,
that~\eqref{eq:unit} holds, and that disjoint blocks impose no joint
restrictions. We allow arbitrary such tables in this local problem.
For the hierarchy they are the tables of the children of $U$.

Write $Q$ for the quotient on $\BB$ with arcs between distinct blocks.
Write $\ell$ for the nonnegative integer lengths of these arcs and $D$
for the positive integer lower bound on the length of any directed cycle.
All internal edges have length zero. A completion chooses arcs of $Q$
with disjoint left endpoints and disjoint right endpoints, avoiding the
occupied endpoints. It then uses one entry of each block table for the
remaining internal work. The local goal is to return the costs up to $B$
of all such completions satisfying
\begin{equation}\label{eq:localroot}
                   qD+\ell(F)\le RD,\qquad q=|I|=|J|.
\end{equation}
This includes the case of just one block. We count a lookup of a table
entry as one operation in addition to the time to read its $O(B+1)$ bits.

\begin{lemma}[Local composition]\label{lem:local}
For the local problem, if $q\le R$ and the numerical bounds of
\thm{thm:budget} hold, the set of costs in~\eqref{eq:localroot} can be
computed in deterministic time $n^{O(R\log(R+1))}$ given access to the
block tables. The number of blocks does not enter the exponent.
\end{lemma}
We prove the lemma in Sections~\ref{sec:cuts}--\ref{sec:compose}.
The following reduction explains how the boundary enters the geometry.

\step{Closing the boundary}
Pair $I$ with $J$ by an arbitrary bijection. Add the resulting $q$ edges
as distinguished, mandatory \emph{virtual edges}, each of cost zero and
length $D$. Even if both endpoints are in one block, treat the edge as
a length-$D$ loop for this argument. Adding them to $F$ yields a perfect
matching on $U$ of length $qD+\ell(F)$. Conversely, removing them leaves
precisely the required completion. Only the occupied endpoints are passed to the
block tables, as illustrated in Figure~\ref{fig:virtual}.

\step{Guessing the long arcs}
Call an arc heavy if its length is greater than $D/4$ and light otherwise.
Every permitted augmented matching has at most $4R$ heavy arcs including
the virtual ones. Try each matching of at most $4R-q$ real heavy arcs
avoiding $I,J$, fix their endpoints, and forbid the remaining heavy arcs.
We must still join blocks through light arcs, including arcs of length
zero.

\begin{figure}[hbpt]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 dot/.style={draw=ink,fill=white,circle,minimum size=6mm,inner sep=1pt,font=\small},
 group/.style={rounded corners=5pt,draw=ink!35,fill=ink!3}]
 \foreach \x/\c in {0/A,3.2/B,6.4/C,9.6/D}{
  \begin{scope}[shift={(\x,0)}]
  \path[group] (-.94,-.83) rectangle (.94,.88);
  \node[font=\small\bfseries,text=ink] at (0,.52) {$\c$};
  \node[dot] (\c l) at (-.45,-.24) {$r$};
  \node[dot] (\c r) at (.45,-.24) {$l$};
  \draw[slate,densely dotted,thick] (\c l) -- (\c r);
  \end{scope}}
 \draw[sea,thick,->] (Ar) -- (Bl);
 \draw[sea,thick,->] (Br) -- (Cl);
 \draw[sea,thick,->] (Cr) -- (Dl);
 \draw[->,rust,dashed,thick,rounded corners=5pt] (Dr.south) -- (10.05,-1.35) -- node[below,font=\small]{virtual edge of length $D$} (-.45,-1.35) -- (Al.south);
 \draw[slate!90,dashed] (4.8,-.91)--(4.8,1.0);
 \node[anchor=south,font=\small,text=slate] at (4.8,.97) {one local cut};
\end{tikzpicture}
\caption{A completion with one occupied right endpoint in $A$ and one
occupied left endpoint in $D$. The virtual edge closes the path.
The cut fixes a real arc from $B$ to $C$. The dotted pairs denote
visits within blocks, not required matching edges.}
\label{fig:virtual}
\end{figure}

\section{A bounded sequence of directed ball cuts}\label{sec:cuts}
Fix a permitted completion and the guess of its heavy arcs. We prove
the existence of a suitable sequence of cuts for this completion.
The algorithm will try all the choices needed by the proof.
Set
\begin{equation}\label{eq:constants}
  h=\ceil{\log_2(18R)},\qquad
  K=(4+48h)R,\qquad t_{\max}=36Rh .
\end{equation}
The distance $\dist$ is directed shortest-path distance under $\ell$
in the \emph{whole} quotient $Q$, before fixing or forbidding any arcs.
A virtual edge cannot shorten a distance below $D$ and can be ignored.
For $v\in Q$ use the two balls
\[
 B^+(v,r)=\{x:\dist(v,x)\le r\},\qquad
 B^-(v,r)=\{x:\dist(x,v)\le r\}.
\]
A region $A$ is a subset of $\BB$. We also use $A$ for the union of
its label sets when referring to original endpoints. Each cut intersects
a ball with $A$ and separates this intersection from its complement in $A$.

\subsection{Two disjoint balls of positive mass}
Let $E_A$ consist of all selected real light arcs between blocks of $A$,
$W=\sum_{e\in E_A}\ell_e$, and for $S\subseteq A$ define
\[
        m(S)=\sum_{e=(u,v)\in E_A}\ell_e
                    \bigl(\one_{\{u\in S\}}+\one_{\{v\in S\}}\bigr).
\]
Here $u,v$ denote blocks. In particular $m(A)=2W$.

\begin{lemma}[Choice of direction]\label{lem:direction}
If $W\ge D$, there is a center and a direction such that the resulting
intersections $S(r)$ with $A$ satisfy
\[
                  W/(18R)\ \le\ m(S(r))\ \le\ W
               \qquad (D/4\le r\le D/3).
\]
\end{lemma}
\begin{proof}
Decompose the augmented perfect matching into permutation cycles and
project them to blocks, suppressing real internal edges. Every nonempty
projected walk has length $w\ge D$, since it contains a virtual edge or
a directed cycle of $Q$. Their total length is at most $RD$.

Open each walk at one position and let $x_e,y_e$ be the cumulative
lengths immediately before and after an arc occurrence $e$. Within this
walk give $e$ the index
\[
                \floor{4x_e/D}+\floor{4y_e/D}.
\]
Both summands are nondecreasing. Two arcs with the same index therefore
have their tails at forward distance less than $D/4$ in walk order, and
the same is true of their heads. The corresponding subwalks cannot
use a virtual edge. They certify distances in $Q$ even when the walks
leave $A$. The number of indices is at most $2\floor{4w/D}+1\le9w/D$.
Keeping the walks separate gives at most $9R$ classes in total.

Since these classes partition the selected occurrences, some class
contains arcs of $E_A$ of total length at least $W/(9R)$.
In their order on the walk choose a weighted median $e=(u,v)$ of
positive length. Both the prefix and the suffix, including $e$ in
both, have at least half this weight. The reverse ball at $u$ of
radius $D/4$ contains the tails of the prefix, and the forward ball
at $v$ contains the heads of the suffix. Each intersection therefore has mass
at least $W/(18R)$.

Even at radius $D/3$ the balls are disjoint (Figure~\ref{fig:balls}). An intersection would
give a walk from $v$ to $u$ which, together with $e$, has length at
most $2D/3+D/4<D$ and contains a cycle. Since the two masses sum to
at most $2W$, choose the ball of smaller mass at $D/3$. Monotonicity
gives the conclusion throughout the interval.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 centre/.style={draw=ink,fill=white,circle,minimum size=7mm,inner sep=0pt}]
 \foreach \x/\tint in {0/sea,6.1/rust}{
  \draw[draw=\tint,densely dashed] (\x,0) ellipse (2.38cm and 1.01cm);
  \draw[fill=\tint!6,draw=\tint!45] (\x,0) ellipse (1.91cm and .76cm);
 }
 \node[centre] (u) at (0,0) {$u$};
 \node[centre] (v) at (6.1,0) {$v$};
 \node[text=sea] at (0,1.36) {reverse ball at $u$};
 \node[text=rust] at (6.1,1.36) {forward ball at $v$};
 \draw[ink,very thick,->] (u) -- node[fill=white,inner sep=2pt] {$e$} (v);
 \node[above,text=slate,font=\small] at (3.05,.12) {$\ell_e\le D/4$};
 \foreach \y in {-.31,.31}{
    \fill[sea] (-1.35,\y) circle (1.9pt);
    \draw[sea,thick,->] (-1.35,\y) -- (u);
    \fill[rust] (7.45,\y) circle (1.9pt);
    \draw[rust,thick,->] (v) -- (7.45,\y);
 }
 \node[below,text=slate,font=\small] at (0,-1.05) {prefix tails};
 \node[below,text=slate,font=\small] at (6.1,-1.05) {suffix heads};
\end{tikzpicture}
\caption{The shaded balls have radius $D/4$ and the dashed boundaries
represent radius $D/3$. The short arrows represent paths. A shared
vertex of the larger balls would give a return path from $v$ to $u$
of length at most $2D/3$.}
\label{fig:balls}
\end{figure}

\subsection{Paying for new endpoints}
In the chosen direction, orient the calculation so that the ball is
forward. For a reverse ball this means reversing all arcs for the
following count. Let $b$ count only the arcs of $E_A$ leaving the ball
in this orientation.

\begin{lemma}[Choice of radius]\label{lem:radius}
For $W\ge D$ there is a nontrivial cut $S,A\setminus S$ from
\lem{lem:direction} with radius in
$\{s/(12h):3hD\le s<4hD,\ s\in\mathbb Z\}$ such that, for
$m=m(S)$ and the internal light length $W'$ of either side,
\begin{equation}\label{eq:cut}
 Db\le24hm,\qquad 2W'+m\le2W,\qquad 36R(W-W')\ge W .
\end{equation}
\end{lemma}
\begin{proof}
Measure distances in units of $1/(12h)$, truncating at $12hD$ also
for unreachable vertices. Write $m_s$ and $b_s$ for the mass and
outgoing count at integer radius $s$ in these units.
Partition $[3hD,4hD]$ into $h$ intervals of width $D$.
For some left endpoint $a$ we have $m_{a+D}\le2m_a$.
Otherwise $m_{4hD}>2^hm_{3hD}\ge W$, contradicting
\lem{lem:direction}.

For an arc $f$ whose tail and head have scaled distances $x_f,y_f$,
we have $y_f\le x_f+12h\ell_f$. It leaves the ball only for
$x_f\le s<y_f$. In particular a zero-length arc never leaves. Summing
over the chosen interval gives
\[
 \sum_{s=a}^{a+D-1} b_s
 \le 12h\sum_{f\in E_A:\ x_f\le a+D}\ell_f
 \le 12h\,m_{a+D}\le24h\,m_a .
\]
Some $s$ satisfies $Db_s\le24h\,m_a\le24h\,m_s$.
The two internal lengths are at most $m_s/2$ and $W-m_s/2$,
respectively. The former is at most the latter since $m_s\le W$.
Thus $W-W'\ge m_s/2\ge W/(36R)$. Both sides are
nonempty because $0<m_s<2W$.
\end{proof}

\begin{lemma}[Depth and occupied endpoints]\label{lem:depth}
The fixed completion admits a binary tree of cuts of depth at most
$t_{\max}$ whose leaves have internal light length strictly below $D$.
Every region has at most $K$ occupied endpoints on each side, and at
most $2K$ selected light arcs cross each cut.
\end{lemma}
\begin{proof}
At a region let $p$ be the number of occupied left endpoints. These
come from the original boundary, fixed heavy arcs and arcs crossing
previous cuts. The right count is also $p$, because the remaining
matching covers equally many left and right vertices in the region.

Apply \lem{lem:radius} whenever $W\ge D$. Let $b'$ count crossings in
the opposite direction, and $p_1,p_2$ be the new counts on one side of
each child. Then
\[
                  p_1,p_2\le p+b,\qquad p_1+p_2=p+b+b'.
\]
For a forward ball, count left endpoints inside and right endpoints
outside. Each gains only the $b$ crossings leaving the ball. For a
reverse ball interchange left and right. The equality follows by counting
all occupied left endpoints. This argument allows $b\ne b'$.

For either child, using~\eqref{eq:cut},
\begin{equation}\label{eq:potential}
 Dp'+48hW'
 \ \le\ Dp+24hm+48hW'\ \le\ Dp+48hW .
\end{equation}
At the root $p\le4R$ and $W\le RD$. This gives $p'\le K$ throughout
and $b+b'\le2K$. Finally, over any $36R$ consecutive splits along
one branch the total decrease in $W$ is at least its final value, by
summing the last inequality of~\eqref{eq:cut}. Thus each such group
halves $W$. After $36Rh$ splits, the remaining length is at most
$RD/2^h<D$.
\end{proof}

\section{The signed dynamic program at a local leaf}\label{sec:leaf}
We now solve a local subproblem where the selected light arcs must
have total length $s<D$. The region $A$ has $p$ occupied endpoints on
each side. The output is a set of pairs $(b,s)$ of attainable cost and
length, with $b\le B$. Edges fixed before reaching the region have
already occupied their endpoints and are excluded from both coordinates.

\subsection{From occupied endpoints to paths}\label{sec:visits}
Any multiset of arcs of total length less than $D$ has acyclic support
in the quotient. Indeed, a directed cycle would already cost at least
$D$ in length, even using its arcs just once.

In a completion, each block $C\in A$ has two lists of endpoints.
On the right, take the initially occupied endpoints and the heads of
the selected arcs entering $C$. On the left, take the initially occupied
endpoints and the tails of the selected arcs leaving $C$. The two lists
have equal size because a matching internal to $C$ covers all other
endpoints. Pair the lists arbitrarily. Call each pair a \emph{visit}
to $C$, with one right entrance and one left exit. The pair need not be
an edge of the graph.

A visit has at most one predecessor and one successor, determined by
the selected arcs between blocks. Acyclicity therefore gives $p$ paths
of visits, starting at the initially occupied right endpoints and ending
at the initially occupied left endpoints. A path with no arc between
blocks consists of a single visit. Distinct paths can visit the same
block (Figure~\ref{fig:visits}). This is the reason a separate test of each path would be insufficient.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 v/.style={circle,minimum size=5.8mm,draw=ink,fill=white,inner sep=1pt,font=\small}]
 \foreach \z/\tag in {0/A,3.9/C,7.8/B}{
  \draw[fill=sea!4,draw=ink!28,rounded corners=6pt] (\z-.92,-.9) rectangle (\z+.92,.9);
  \node[font=\small,text=ink] at (\z,1.17) {Block $\tag$};
 }
 \node[v] (a1) at (-.45,.43) {$r_1$}; \node[v] (a2) at (.45,.43) {$u$};
 \node[v] (c1) at (3.45,.43) {$v$}; \node[v] (c2) at (4.35,.43) {$l_1$};
 \node[v] (c3) at (3.45,-.43) {$r_2$}; \node[v] (c4) at (4.35,-.43) {$x$};
 \node[v] (b1) at (7.35,-.43) {$y$}; \node[v] (b2) at (8.25,-.43) {$l_2$};
 \draw[sea,dashed,thick] (a1)--(a2); \draw[sea,dashed,thick] (c1)--(c2);
 \draw[rust,dashed,thick] (c3)--(c4); \draw[rust,dashed,thick] (b1)--(b2);
 \draw[sea,->,thick] (a2)--node[above,font=\footnotesize] {arc 1} (c1);
 \draw[rust,->,thick] (c4)--node[below,font=\footnotesize] {arc 2} (b1);
 \node[sea,anchor=east,font=\small] at (-1.07,.43) {path 1};
 \node[rust,anchor=west,font=\small] at (8.87,-.43) {path 2};
\end{tikzpicture}
\caption{The two paths visit $C$ at different positions. Their joint
test uses the occupied left set $\{l_1,x\}$ and right set $\{v,r_2\}$.
Dashed segments are local pairings. A schedule may process the two visits
to $C$ simultaneously or at different steps.}
\label{fig:visits}
\end{figure}

\subsection{Encoding the cost of a block}
Work in $\RR=\mathbb Z[x]/(x^{B+1})$. For a set $J$ of visits to
$C$, let $I_L(J)$ and $I_R(J)$ be its left and right endpoint sets.
Visits are distinguished by their occurrences, even when their endpoints
coincide. If two visits use the same left endpoint or the same right
endpoint, put $F_C(J)=0$. Otherwise put
\[
            F_C(J)=\sum_{b\in\SSS_C(I_L(J),I_R(J))}x^b .
\]
We include each possible cost only once. Even a block receiving no visit
may contribute a positive cost. Set
\begin{equation}\label{eq:normalize}
 P_C=F_C(\varnothing),\qquad
 P_C^{-1}=\sum_{j=0}^{B}(1-P_C)^j,\qquad
 H_C(J)=P_C^{-1}F_C(J).
\end{equation}
The constant term of $P_C$ is one by~\eqref{eq:unit}. Hence
$(1-P_C)^{B+1}=0$ in $\RR$, so this inverse exists and
$H_C(\varnothing)=1$.

We use a second inverse, this time for subset convolution on visits.
For any given set of visits, compute on its subsets
\begin{equation}\label{eq:inverse}
 G_C(\varnothing)=1,\qquad
 G_C(J)=-\sum_{S\subsetneq J}G_C(S)H_C(J\setminus S)
                    \quad(J\ne\varnothing).
\end{equation}
The sum omits $S=J$. Restoring that term gives the equivalent identity
\begin{equation}\label{eq:delta}
               \sum_{S\subseteq J}G_C(S)H_C(J\setminus S)
                    =\one_{\{J=\varnothing\}} .
\end{equation}
The normalization in~\eqref{eq:normalize} is what makes the recursion
in~\eqref{eq:inverse} valid without any division by an integer.
A zero value of $F_C(J)$ need not imply $G_C(J)=0$.

\subsection{Advancing subsets of labels}\label{sec:advance}
Label the $p$ occupied right endpoints and try each bijection to the
$p$ occupied left endpoints as prescribed destinations. For a fixed
bijection a state records one current right endpoint or a finished
symbol for each label, the total length used, and the number of steps.
Its value is a polynomial in $\RR$. Initially the labels are at their
starting endpoints, length and step count are zero and the value is one.

\begin{enumerate}
\item Choose a nonempty subset of unfinished labels. For each chosen
label, either take a light arc from its current block to another block
of $A$, or finish at its prescribed destination if that destination is
in its current block. An arc move puts the label at the head of the arc.
\item Each choice creates one visit from the current right endpoint to
the tail of the arc or to the final left endpoint. Write $S_C$ for the
visits created in $C$ at this step, and $a_0$ for the cost of the arcs
taken, counted with multiplicity. Multiply the state value by
\begin{equation}\label{eq:sign}
                         -x^{a_0}\prod_{C\in A}G_C(S_C).
\end{equation}
Increase the length by the sum of arc lengths with multiplicity.
Discard moves reaching length at least $D$. Add the contribution to
the new state in the next step layer.
\item Sum finished states by length over all step counts and bijections,
then multiply by $\prod_{C\in A}P_C$. Record $(b,s)$ if the coefficient
of $x^b$ in the resulting polynomial for length $s$ is positive.
\end{enumerate}
No test for earlier use of an endpoint is made during a transition.
In particular the temporary walks may conflict. For $p=0$ there are
no moves, and the result is just $\prod_{C\in A}P_C$ at length zero.

\subsection{Why the signs enforce compatibility}
A \emph{path tuple} specifies, for each label, its sequence of arcs
and its prescribed final endpoint. We first fix the tuple and sum over
all its schedules, meaning all legal orders of advancing nonempty subsets
of labels. A tuple here is only required to respect the starting points,
the destination bijection and the block incidences. Its arcs may conflict.

\begin{lemma}[Cancellation for a fixed tuple]\label{lem:tuple}
Fix a path tuple of total length less than $D$. Let $J_C$ be all its
visits to block $C$ and $a_{\rm ext}$ the total cost of its arcs.
After summing products of~\eqref{eq:sign} over schedules and restoring the factors
$P_C$, its contribution is
\begin{equation}\label{eq:contribution}
                    x^{a_{\rm ext}}\prod_{C\in A} F_C(J_C)
                    \quad\text{in }\RR .
\end{equation}
\end{lemma}
\begin{proof}
Factor out the common monomial $x^{a_{\rm ext}}$. For any set $J$
of remaining visits reachable in a schedule, let $E(J)$ consist of the
next visit on each unfinished path. For $S\subseteq J$ put
$G(S)=\prod_C G_C(S_C)$ and $H(S)=\prod_C H_C(S_C)$, with subscripts
denoting restrictions to blocks. Write $A(J)$ for the remaining signed
sum without the monomial. Splitting by the next step gives
\[
 A(\varnothing)=1,\qquad
 A(J)=-\sum_{\varnothing\ne S\subseteq E(J)}G(S)A(J\setminus S)
                  \quad(J\ne\varnothing).
\]
The length test never cuts a schedule of this tuple short since lengths
are nonnegative.

We claim that $A(J)=H(J)$. For $J\ne\varnothing$, take a topological
ordering of the arc support and let $C$ be the first block having a
remaining visit. Every remaining visit in $C$ is available now. Indeed,
a predecessor still to be processed would lie in an earlier block.
Thus $J_C\subseteq E(J)$. Holding choices outside $C$ fixed and using
\eqref{eq:delta} gives
\[
 \begin{aligned}
 \sum_{S\subseteq E(J)}G(S)H(J\setminus S)
 &=\sum_{T\subseteq E(J)\setminus J_C}
       \left(\prod_{V\ne C}G_V(T_V)H_V(J_V\setminus T_V)\right)
       \underbrace{\sum_{P\subseteq J_C}
           G_C(P)H_C(J_C\setminus P)}_{=\,0}\\[-2pt]
 &=0 .
 \end{aligned}
\]
The empty choice contributes $H(J)$. Moving that term to the other
side proves the claim by induction on $|J|$, including the initial
case $H(\varnothing)=1$. Multiplying back the monomial and all $P_C$,
including those for unvisited blocks, proves~\eqref{eq:contribution}.
\end{proof}

\step{A collision in one block}
Suppose two visits $u,v$ are individually possible but use the same
left endpoint. When both are available and no other visits remain,
the two orders of singleton moves contribute $2H_C(\{u\})H_C(\{v\})$
after removing the common monomial. The simultaneous move contributes
$-G_C(\{u,v\})=-2H_C(\{u\})H_C(\{v\})$, since $H_C(\{u,v\})=0$.
Forbidding this simultaneous move can therefore introduce a false
positive. Likewise, if $P_C=1+x$ and a visit leaves only cost zero,
the normalized value for $B=3$ is $1-x+x^2-x^3$. The negative
coefficients are essential when $P_C$ is restored.

\begin{lemma}[Correctness at a local leaf]\label{lem:leaf}
The algorithm of \secname{sec:advance} returns exactly the attainable
pairs $(b,s)$ with $b\le B$ and $s<D$.
\end{lemma}
\begin{proof}
Every complete execution determines a path tuple and a schedule.
Conversely these data determine the execution, including its bijection.
Occurrences on different labels remain distinguished when the underlying
arcs agree. A label cannot visit a block twice, since a repetition would
give a nonempty closed walk of length less than $D$. Hence at most
$p|A|$ steps are needed, where $|A|$ counts blocks.

For a fixed bijection the available moves and their coefficients depend
only on the current state and the choices in this step. Relabeling a set
of visits by occurrence names does not change its value in
\eqref{eq:inverse}. By distributivity, adding incoming coefficients before
continuing gives the same sum as expanding all executions. Truncating
cost at $B$ is safe because no multiplication reduces the degree.

By \lem{lem:tuple} each tuple's final polynomial has nonnegative
coefficients. A conflict of left endpoints or of right endpoints
makes one of its factors zero. Otherwise, a surviving monomial selects
an attainable internal cost at each block. Choose completions witnessing
those costs. Together with the prescribed arcs they cover precisely the
free endpoints, and the cost and length are the recorded ones.
Conversely, the pairings of \secname{sec:visits} turn any true completion
into at least one tuple giving its monomial. Its coefficient need not
count perfect matchings, but positivity is equivalent to feasibility.
\end{proof}

The strict inequality $s<D$ is used twice. It gives a first block in the
cancellation argument and bounds the number of visits. A region of
length exactly $D$ is handled by splitting.

\section{Completing the algorithm}\label{sec:compose}

\subsection{Local tables and the induction over the hierarchy}
For a fixed invocation of the local problem, a state consists of a
region $A$, two sets of occupied endpoints in it and a remaining depth
$t\in\{0,\ldots,t_{\max}\}$. The table contains pairs of cost and light
length contributed inside $A$. It excludes the costs and lengths of
arcs that produced the occupied endpoints. Reject unequal set sizes
and sizes larger than $K$. Algorithm~1 uses the same distances for all guesses.

\begin{figure}[htbp]
\small
\ruleline
\heading{Algorithm 1}\quad Combining the children of $U$ for a request $(I,J)$
\ruleline
\noindent\textbf{Input.} Block tables, arcs of $Q$, lengths, $D,R,B$ and occupied sets.
\par\noindent\textbf{Output.} The attainable costs satisfying~\eqref{eq:localroot}.
\begin{enumerate}[label=\arabic*.,leftmargin=1.65em,nosep,itemsep=2.5pt]
\item If $|I|\ne|J|$ or $|I|>R$, return $\varnothing$. Set $q=|I|$.
Compute directed distances and the constants in~\eqref{eq:constants}.
\item For each real heavy matching $Y$ of size at most $4R-q$ avoiding $I,J$,
add its left and right endpoints to $I,J$, respectively, obtaining $I',J'$.
For each $(b,s)$ in $\textsc{Solve}(\BB,I',J',t_{\max})$, record
$b+c(Y)$ if it is at most $B$ and $qD+\ell(Y)+s\le RD$.
Return the union of recorded costs.
\end{enumerate}
\smallskip
\noindent\textbf{Memoized procedure} $\textsc{Solve}(A,I_A,J_A,t)$
\begin{enumerate}[label=\arabic*.,leftmargin=1.65em,nosep,itemsep=2.5pt]
\item Return $\varnothing$ if $|I_A|\ne|J_A|$ or $|I_A|>K$.
Initialize the table with all short pairs from \secname{sec:leaf}.
\item If $t>0$, try all nontrivial ball cuts $S,V=A\setminus S$ from
\lem{lem:radius}, trying all centers and both orientations. For each cut
try every matching $Z$ of at most $2K$ light arcs across the cut in either
direction, avoiding $I_A,J_A$.
\item For each such choice, occupy the endpoints of $Z$ in addition to
$I_A,J_A$. Restrict the new sets to each side and call $\textsc{Solve}$
on both sides with depth $t-1$. Combine all returned pairs
by~\eqref{eq:join}. Return the resulting table after all choices.
\end{enumerate}
\ruleline
\end{figure}

For a cut $A=S\mathbin{\dot\cup}V$ and crossing matching $Z$, the two
recursive calls use the restrictions of the enlarged occupied sets.
For every pair of entries $(b_S,s_S),(b_V,s_V)$ insert
\begin{equation}\label{eq:join}
          (b,s)=\bigl(c(Z)+b_S+b_V,\ \ell(Z)+s_S+s_V\bigr)
          \quad\text{if } b\le B,\quad D\le s\le RD .
\end{equation}
All other light arcs crossing this cut are forbidden in this choice. Each arc is charged once, at
the split separating its endpoints or in one of the two parts.

\begin{proof}[Correctness in \lem{lem:local}]
For soundness, every short pair is feasible by \lem{lem:leaf}. Each
join combines two completions on disjoint sets of blocks and the edges
of $Z$. The newly occupied endpoints prevent conflicts with $Z$.
Each block remains intact in one part, so its internal conditions
survive. Adding the guessed heavy arcs and checking~\eqref{eq:localroot}
therefore returns only attainable costs.

For completeness, fix any permitted completion and choose its actual
heavy arcs. At every split in \lem{lem:depth} take exactly its crossing
arcs. All these choices are enumerated. At a local leaf the remaining
length is less than $D$, so its pair is present by \lem{lem:leaf}.
At each split the unsplit length was at least $D$, so~\eqref{eq:join}
preserves the required pair. No partial cost exceeds $B$. Following this
tree up to its root recovers the desired cost. We need completeness only
at the entrance to the local problem. A state reached with little depth
left need not contain every attainable long pair.
\end{proof}

\step{Passing to the next level}
Evaluate the entries~\eqref{eq:support} from the singleton leaves upward.
When $U$ calls a block table in~\eqref{eq:normalize}, the visits describe
exactly the endpoints of that child occupied from outside it. The table
imposes its own bound $R$, even when the current local region has up to
$K$ occupied endpoints on each side. The condition at a descendant
depends only on the edges internal to that descendant. Induction using
\lem{lem:local} therefore gives~\eqref{eq:support} at every node. The
root accepts precisely when $B\in\SSS_{[n]}(\varnothing,\varnothing)$.

\subsection{Running time and bit complexity}\label{sec:time}
Each local region is the intersection of the starting set of blocks
with at most $t_{\max}$ balls or their complements. There are at most
$2|\BB|hD$ choices of center, orientation and scaled radius, a polynomial
in $n$. Thus there are $n^{O(Rh)}$ regions, even if their actual number
of blocks is large. Including the occupied sets of size at most $K$ and
the depth leaves $n^{O(Rh)}$ states. There are $n^{O(R)}$ heavy guesses
and $n^{O(K)}$ choices of crossing arcs per cut. Each join combines two
sets of polynomially many pairs.

In a short computation $p$ counts occupied endpoints on one side, so
$p\le\min\{K,n\}$. There are $p!\le n^p\le n^K$ possible bijections
even if $K>n$, at most $(n+1)^p$ position vectors, at most $p|\BB|+1$
step layers and $D$ length values. The number of moves at a state is
$n^{O(p+1)}$. For each move, evaluating~\eqref{eq:inverse} takes
$O(3^p)$ subset terms per block, with table lookups and polynomial
arithmetic. We never tabulate sets of all past visits.

\step{Intermediate coefficients}
We give an explicit bound that also covers sums before cancellation.
For a truncated polynomial $P=\sum_{j=0}^B p_jx^j$, put
$\|P\|=\sum_{j=0}^B |p_j|3^{-j}$. Truncation only decreases this norm,
so $\|P Q\|\le\|P\|\|Q\|$. Since $F_C(J)$ has zero-one coefficients
and $P_C$ has constant term one,
\[
 \|F_C(J)\|\le 3/2,\qquad \|1-P_C\|\le1/2,\qquad
 \|P_C^{-1}\|\le2,\qquad \|H_C(J)\|\le3 .
\]
The inverse bound follows from~\eqref{eq:normalize}. For $a=|J|\ge1$,
expanding~\eqref{eq:inverse} gives one signed product per ordered set
partition of $J$. There are at most $\sum_{i=1}^a i^a\le a^{a+1}$ such
products, each of at most $a$ factors. Hence even the sum of their norms
is at most $3^a a^{a+1}$.

Each label visits each block at most once, so a partial or full execution
has at most $p|\BB|\le n^2$ visits in total. Multiplying the bounds
above over all batches, including the final factors $P_C$, gives
$n^{O(n^2)}$ per execution. Monomial shifts do not increase the norm.
An execution is encoded by its destination bijection and a list of
visits, each specifying a label, an arc or stop, and one bit marking the
end of a step. There are at most $n^{O(n^2)}$ such encodings.
The triangle inequality therefore gives the same order of bound on
the norm at any state, including partial sums. Since $|p_j|\le3^B\|P\|$,
the coefficients need $O(B+n^2\log n)$ bits, with $B\le n$ here.
Only supports pass to the parent.

This proves the time bound of \lem{lem:local}. The hierarchy has at most
$n-1$ internal nodes, each with at most
$\sum_{q=0}^{\min(R,|U|)}\binom{|U|}{q}^2\le(n+1)^{O(R)}$
requests. Compute each answer once. The running time is the sum of the work at the nodes. Since
$h=O(\log(R+1))$, the claimed bound follows.

\subsection{Recovering a witness}
Keep the labels, costs, hierarchy, lengths and budgets fixed.
If the root accepts, try deleting each nondiagonal edge once, retaining
a deletion exactly when the root still accepts after recomputation.
The diagonal remains available for~\eqref{eq:unit}, and deleting arcs
cannot create a short cycle. With fixed budgets the feasible family
only shrinks. Thus every nondiagonal edge still present at the end is
necessary in every remaining solution. Select these edges and fill in
the remaining pairs on the diagonal. Undoing the labeling yields the
required matching. This extra polynomial factor preserves the bounds in
\thm{thm:budget} and \thm{thm:main}.

\section{A bound from the first attainable gap}\label{sec:gap}

For this application we construct a partition directly from $G$ and
its minimum-weight matching $M$. The important feature is that many
edges can have reduced cost zero, and these edges may contain directed
cycles. Giving them arbitrarily small positive lengths would not
control how many of them a target matching uses.

\begin{lemma}\label{lem:gap}
If a strictly larger red count than $a$ is attainable, its minimum
increment is
\begin{equation}\label{eq:gap}
        d=\min_{e=(i,j):\,c_e>0}\bigl(c_e+\dist_c(j,i)\bigr)
\end{equation}
in the directed graph of matched pairs, with minimum over the empty
set equal to infinity. An infinite value means that only $a$ is attainable.
\end{lemma}
\begin{proof}
A permutation of positive cost contains a positive-cost simple cycle.
Conversely, a simple cycle extends to a permutation by filling in all
other diagonal edges. A positive-cost cycle contains a positive-cost
arc, and a shortest return path for such an arc may be chosen simple,
since $c\ge0$. This proves the formula and the assertion about infinity.
\end{proof}

\begin{proof}[Proof of \thm{thm:gap}]
Compute $a$, reduced costs and $d$ as above. After the trivial cases
we have $0<d\le B$ and $C=\ceil{B/d}$. Take as blocks the strongly
connected components of the subgraph formed by the arcs of reduced
cost zero.

Every positive-cost arc internal to a block has cost at least $d$, by
a zero-cost return path. Guess the set $Y$ of all such arcs in the
target matching. At most $C$ are used, and we discard sets with an
endpoint conflict or $c(Y)>B$. Forbid every other positive-cost
internal arc. Within a block the remaining edges have cost zero. The
block table for any occupied sets is thus either $\{0\}$ or empty,
as determined by a bipartite perfect matching test on the remaining
endpoints. The empty-boundary entry contains zero by the diagonal.

On the quotient of the blocks use $\ell=c$ on interblock arcs and
$D=d$. A directed cycle in the quotient lifts to a closed walk by
inserting zero-cost paths inside the components. It has positive cost,
since the condensation of the zero-cost graph is acyclic. Its
decomposition contains a positive-cost simple cycle, so its length
is at least $d$.

Use the endpoints of $Y$ as the occupied sets in \lem{lem:local}.
We need the remaining cost to be exactly $B-c(Y)$. For any completion
of that cost its length equals its cost and
\[
                 |Y|d+B-c(Y)\le B\le Cd .
\]
Thus the local budget with $R=C$ preserves every required completion.
The converse follows by restoring $Y$. The number of guesses is
$n^{O(C)}$, and all block lookups take polynomial time. For witness
recovery we may use the deletion procedure of \secname{sec:compose}
with the components and $d$ fixed. Deletions keep all length lower
bounds valid and preserve the zero-cost diagonal.
\end{proof}

\subsection{Packing after contracting zero-cost components}
The same partition gives a refinement of the gap test. Keep positive-cost
internal arcs as loops in the quotient, with their original endpoints,
and discard all internal zero-cost arcs from the quotient. Write $\rho$
for the maximum over $X\in\XX_k$ of the fractional cycle packing with
capacities $X_e$ in this multigraph, including the loops. Each cycle
costs at least $d$, so $\rho\le B/d$. The dual in \secname{sec:dual}
applies without the exterior term, with the extra constraint
$\lambda_e\ge1$ for each loop.

Cap the dual lengths at one as in \secname{sec:dual}. Every loop now
has dual length exactly one and rounded length $D=n$. For
$R=\ceil{\rho}+1$, every target has total length at most $RD$.
Guess its set $Y$ of loops, a matching of at most $R$ arcs, and discard
the other loops. Apply \lem{lem:local} to the zero-cost block tables
with the endpoints of $Y$ occupied. Since $\ell(Y)=|Y|D$, the charge
$qD$ in~\eqref{eq:localroot} is exactly the length of the guessed loops.
It suffices to test for cost $B-c(Y)$ in the returned set.
Restoring $Y$ gives the required matching. The same time bound holds
with this value of $R$.

\subsection{Gap versus rank}
For $t\ge2$, take a directed cycle of length $2t$, color its first
$t$ arcs red and its last $t$ arcs blue, and add a two-arc detour for
each blue arc via its own new vertex. Color the first arc of each
detour red and the second blue. Include blue diagonal edges at all
vertices. Every nontrivial cycle travels around the original circuit
once, choosing any subset of the detours. Hence the attainable counts
are exactly $\{0\}\cup\{t,t+1,\ldots,2t\}$. For
$k=\floor{3t/2}$, the rank of $k$ among distinct counts is linear
in $t$ from either end, whereas $C=2$.

Conversely, two directed cycles sharing just one vertex, of respective
red counts one and $t$, with blue diagonal edges and no other arcs,
give precisely $\{0,1,t\}$. Here the lower-end ratio for $k=t$ is
$t$ and the rank is three. These examples compare parameters. The
rank algorithm of~\cite{EHTW} also applies outside the bipartite setting.

\section{Comparison with perfect matching width}\label{sec:width}
We compare $\mu$ with a parameter of the uncolored graph. In a
perfect matching decomposition, the leaves of an unrooted cubic tree
correspond to the $2n$ individual vertices of $G$. Its width is the
maximum, over edges of the tree and perfect matchings of $G$, of the
number of matching edges crossing the induced cut. The minimum width
is $\pmw(G)$~\cite[Definitions 1.20 and 1.21 in the preprint]{GKW}.
The tree in \thm{thm:main} instead has a leaf for each matched pair.

\begin{proposition}\label{prop:pmw}
From a perfect matching decomposition of width $w_0$ one can construct
in polynomial time a binary hierarchy $\TT$ with
$\mu(\TT,k)\le3w_0/2$. The same hierarchy works for every nonempty
slice $\XX_k$ for fixed $M$.
\end{proposition}
\begin{proof}
Restrict the cubic tree to the minimal subtree spanning the left
vertices, suppress vertices of degree two and root at the midpoint of
any edge. For each proper node $A$, an edge of the original tree
induces a cut with one shore $S$ whose left labels are precisely $A$.
Replace the right vertices in $S$ by $M(A)$ to obtain $S'$.
This adapts the pairing argument of Hatzel, Rabinovich and
Wiederrecht~\cite[Proposition 4.6 in the preprint]{HRW}.
Exactly $|M\cap\delta(S)|\le w_0$ vertices change sides, where
$\delta(S)$ is the set of edges crossing $S$.

Every $X\in\XX_k$ is a convex combination of perfect matchings of
$G$, possibly of different red counts. Indeed, its positive entries
satisfy Hall's condition. Repeatedly subtract a perfect matching times
its smallest used entry, normalizing the remainder when necessary.
This proves $X(\delta(S))\le w_0$, where $X$ on an edge set denotes
its total mass. Each moved vertex has unit incident mass, so
\[
             2q_A(X)=X(\delta(S'))\le X(\delta(S))+w_0\le2w_0 .
\]
This argument also bounds $q_A$ at leaves. At the root $q=0$.

For siblings $A,B'$ with parent $U$, every cycle uses one arc in each
direction. Pairing flows in the two directions gives, for fixed $X$,
\begin{equation}\label{eq:binary}
\begin{aligned}
 q_U+\nu_U
 &=q_U+\min\{X(A,B'),X(B',A)\}\\
 &\le q_U+\tfrac12\bigl(q_A+q_{B'}-q_U\bigr)
   =\tfrac12(q_U+q_A+q_{B'})\le 3w_0/2 .
\end{aligned}
\end{equation}
Taking both maxima proves the assertion.
\end{proof}

The comparison is particularly simple on a binary hierarchy. Let
$\gamma$ be the maximum $q_A(X)$ over all proper nodes, including
leaves, and $X\in\XX_k$. Then
\[
                          \gamma\le\mu\le3\gamma/2 .
\]
For the lower bound, count the flow at $A$ first by outgoing arcs and
then by incoming arcs. In either direction, its portion involving the
exterior of $U$ is at most $q_U$. Use the minimum in~\eqref{eq:binary}.
The upper bound follows from the same display. On a given binary tree
one can thus directly enumerate the bounded crossing sets, keeping red
counts as well as endpoints, as in the counting algorithm
of~\cite[Proposition 6.13 in the preprint]{GKW}. The point of
\thm{thm:main} is to allow nodes of unbounded arity without charging
for the sum of their children's boundary sizes.

\subsection{A family with constant packing and unbounded width}
Let $\TT_{\rm star}$ denote the hierarchy with all singleton leaves
attached to the root.
\begin{proposition}\label{prop:sep}
For every even $r\ge6$ there is a bipartite graph with $n=r^2$ vertices
on each side, $k=5r/2$, and a hierarchy $\TT$ of height two such that
\[
 \mu(\TT,k)=5/4,\qquad
 \pmw(G)\ge2r/3,\qquad
 \mu(\TT_{\rm star},k)\ge r/2+2 .
\]
Every edge belongs to some target matching. The first attainable gap
is one.
\end{proposition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 dot/.style={circle,draw=ink,fill=white,minimum size=6.3mm,inner sep=0pt,font=\small}]
 \filldraw[fill=sea!4,draw=ink!27,rounded corners=7pt] (-.70,-1.10) rectangle (7.02,.95);
 \node[dot] (a) at (0,0) {$1$};
 \node[dot] (b) at (1.65,0) {$2$};
 \node[dot] (c) at (3.3,0) {$3$};
 \node (d) at (4.75,0) {$\cdots$};
 \node[dot] (e) at (6.35,0) {$r$};
 \draw[rust,thick,->] (a) -- (b);
 \draw[bluearc,thick,->,dashed] (b) to[bend left=49] node[below,font=\footnotesize\sffamily] {blue} (a);
 \foreach \u/\v in {b/c,c/d,d/e}\draw[rust,thick,->] (\u) -- (\v);
 \draw[rust,thick,->] (e) -- (8.18,0) node[right,font=\small] {$v_{j,1}$ for any $j$};
 \node[ink,font=\small] at (3.18,.62) {Block $C_i$};
\end{tikzpicture}
\caption{One block in \prop{prop:sep}. Solid arcs are red. The dashed
blue return permits a swap of cost one. Blue diagonal edges are omitted.
The last label can return to its own first label or enter any other block.}
\label{fig:chain}
\end{figure}

\begin{proof}
Partition the labels into $r$ blocks $C_i$, each ordered as
$v_{i,1},\ldots,v_{i,r}$. Put blue edges on the diagonal.
Within each block put red arcs from each label to its successor
and a blue arc from the second label to the first. Add all red arcs
$v_{i,r}\to v_{j,1}$, including $i=j$. There are no other edges (Figure~\ref{fig:chain}).
The diagonal is the unique all-blue perfect matching, and swapping
the first two labels of one block gives cost one. The root of $\TT$
has the blocks as children, each with singleton children.

\step{Integer solutions}
Choose two blocks. In each use the whole forward chain, and send their
last labels bijectively to the two first labels. This costs $2r$.
Swap the first two labels in any $r/2$ remaining blocks and use the
diagonal elsewhere. The result has cost $k$. Since $r-2-r/2\ge1$,
we may leave any specified block untouched. Varying the choices and
the bijection realizes every edge. Returning both chains to their own
starts gives $r/2+2$ disjoint cycles at the star.

\step{Fractional packing}
Let $t_i$ be the mass sent from $v_{i,r}$ to first labels under
$X\in\XX_k$. Balance off the diagonal gives mass $t_i$ on each forward
arc after the first, and at least $t_i$ on the first. Hence
$r\sum_i t_i\le k$. A cycle at the root needs at least two arcs
between blocks, so $\nu_{\rm root}\le k/(2r)=5/4$.
For equality take a matching with one pair of blocks exchanging their
chain ends and another with two disjoint pairs doing so. All other
labels are fixed. Their counts are $2r$ and $4r$. Mixing in proportions
$3/4$ and $1/4$ gives a point of $\XX_k$ and the same mixture of the
one-cycle and two-cycle packings attains $5/4$.
In $C_i$ every internal cycle enters the first label, where external
inflow consumes $q_{C_i}$ units of capacity. Thus
$q_{C_i}+\nu_{C_i}\le1$.

\step{Width}
The last left vertices and first right vertices induce $K_{r,r}$.
Any perfect matching of this subgraph extends by using all forward
arcs. Mark these $2r$ leaves in any cubic decomposition tree. At a
centroid for the marked leaves, every branch has at most $r$ marks.
Such a centroid is reached by following any branch with more than $r$
marks until there is none. The largest branch has $s\in[2r/3,r]$ marks.
If it has $u$ left and $v$ right marks then $u+v=s\le r$. Match all
$u$ to right marks outside and all $v$ to left marks outside, then
pair the remaining marks. The extension crosses this cut at least $s$
times.
\end{proof}

This separates sufficient conditions. A direct algorithm can also exploit the
chains on this family. The example gives no lower bound on solving
these instances by other means.

\section{Choosing the hierarchy and limits of the bounds}\label{sec:limits}
\subsection{Preserving one target or all targets}
The LP of \secname{sec:certificates} ensures that one hierarchy
simultaneously preserves \emph{every} target. The algorithm needs only
one target, provided it survives at every node of the same hierarchy.
The distinction persists even with integral witnesses for all lower
bounds.

\begin{proposition}\label{prop:all}
Let $4\mid n$. In $K_{n,n}$ color the diagonal blue and all other edges
red, and take $k=n/2$. Every hierarchy has $\mu\ge n/4$. Moreover, any
choice of lengths as in \thm{thm:budget} preserving every target matching
requires $R\ge n/4$.
\end{proposition}
\begin{proof}
The blue diagonal is the unique minimum. Descend from the root to a
child of size greater than $n/2$ as long as one exists. At the final
node $U$, every child has size at most $n/2$ and the exterior has size
less than $n/2$. Order the labels with each of these parts consecutive
and pair position $i$ with $i+n/2$ for $1\le i\le n/2$. Members of a
pair are in different parts.

Choose any $n/4$ pairs, transpose their members and fix all other labels.
This target matching contributes one to $q_U$ for each pair meeting
the exterior. Every remaining pair supplies a distinct feasible
two-cycle in the packing, with the original arcs retained even if the
same two children are used repeatedly. Thus $\mu_U\ge n/4$. Each pair
also uses at least $D_U$ in~\eqref{eq:budget}.
\end{proof}

\begin{proposition}\label{prop:one}
For any specified perfect matching $T$ there is a binary hierarchy and
a choice of lengths satisfying the cycle conditions of \thm{thm:budget}
such that $T$ satisfies~\eqref{eq:budget} with $R=1$.
\end{proposition}
\begin{proof}
List the cycles of the permutation $T$ consecutively, each in successor
order, giving $v_1,\ldots,v_n$. The children of
$U_j=\{v_1,\ldots,v_j\}$ are $U_{j-1}$ and $\{v_j\}$ for $j\ge2$.
Take $D=1$, length zero from the older part to the new singleton,
and length one in the reverse direction. Every quotient cycle has
length one. Furthermore,
\[
        q_{U_j}(T)+\ell^{U_j}(T[U_j])
        =q_{U_j}(T)+\one_{\{T(v_j)\in U_{j-1}\}}\le1 .
\]
Inside a cycle only the first term is one. At the end of a nontrivial
cycle only the second is one. At a fixed point both are zero.
\end{proof}

The order in \prop{prop:one} uses the solution. Finding a polynomial
list of orders in deterministic polynomial time, one of which preserves
a target whenever one exists, would solve bipartite Exact Matching by
\thm{thm:budget}. An algorithm constructing a target could in turn
produce such an order. The next bound shows why using a list chosen
solely from the number of labels does not suffice.

\begin{proposition}\label{prop:list}
For a fixed binary hierarchy on $n$ labels and an integer $R\ge1$, at
most $2^n(2R+1)^{2R(n-1)}$ permutations satisfy $q_U\le R$ at every
node. For fixed $R$, no polynomial-size list of binary hierarchies
chosen independently of the input graph on these labels suffices for
all instances, even if lengths may depend on the graph.
\end{proposition}
\begin{proof}
At the leaves record the diagonal choices. Once both children of a node
are processed, each child has at most $R$ unused endpoints on each side.
For each of the at most $2R$ unused left endpoints, record a partner among
at most $2R$ unused right endpoints or defer the choice. Each edge is
recorded at the lowest common ancestor of its two labels. This injective
encoding proves the bound.

For $n=2m+1$ with $m\ge3$, take a blue diagonal and just two disjoint
directed red cycles, of lengths $m$ and $m+1$. At $k=m$ the target
is unique. Varying the cyclic order of the first $m$ labels forces
$(m-1)!$ different permutations. For constant $R$ the bound for a
polynomial list is only $2^{O(n)}$. The diagonal is the unique minimum
in every instance, and~\eqref{eq:budget} implies $q_U\le R$.
\end{proof}

The labels here are fixed independently of the input.
\secname{sec:cover} extends the obstruction to arbitrary arity.

\subsection{Finding blocks by the cost of a cycle}\label{sec:threshold}
In \prop{prop:sep} the inexpensive swaps should be kept inside blocks,
while the longer cycles can connect different blocks. We give a way to
find such a partition without knowing the chains. It works with the same
distances as the first-gap test.

For every nondiagonal arc $e=(i,j)$ put
$\sigma_e=c_e+\dist_c(j,i)$, with value $+\infty$ if no return path exists.
This is the minimum cost of a simple cycle containing $e$, by the argument
of \lem{lem:gap}. For each distinct finite threshold $t$ among these values,
form the partition $\Pi_t$ into strongly connected components of the arcs
with $\sigma_e\le t$. Each retained arc lies on a cycle of cost at most
$t$, and every arc of that cycle is retained. Include also the discrete
partition and the one-part partition. The distinct partitions form a chain
under refinement.

At a block $U$ of any partition in the chain, allow as children the parts
of any finer partition lying in $U$, provided they split $U$ into at
least two parts. Choices in different subtrees may use different thresholds.
Write $\widehat\mu$ for the minimum value of $\mu$ among the hierarchies
generated in this way, for the fixed labeling and a nonempty $\XX_k$.

\begin{proposition}[Choosing the thresholds]\label{prop:threshold}
One can compute $\widehat\mu$ and a hierarchy attaining it in deterministic
polynomial time. On the family of \prop{prop:sep}, $\widehat\mu\le5/4$
even though $C=5r/2$ and $\rho\ge r/2+2$.
\end{proposition}
\begin{proof}
There are at most $n$ distinct partitions, since every strict coarsening
reduces the number of parts. For each allowable split $\mathcal P$ of $U$
compute $m(U,\mathcal P)$ by~\eqref{eq:mu} with children $\mathcal P$.
The LP of \secname{sec:dual} always uses the original slice $\XX_k$.
Set $f(\{i\})=0$ and compute in order of increasing size
\[
 f(U)=\min_{\mathcal P}\max\left\{m(U,\mathcal P),\
                              \max_{V\in\mathcal P} f(V)\right\}.
\]
Once the split is fixed, its score does not depend on the descendants.
Each child can therefore attain its own minimum independently. Induction
gives $f([n])=\widehat\mu$, and recording the minimizing splits yields a
tree. A polynomial number of LPs suffices.

In \prop{prop:sep}, each internal nondiagonal arc lies on the swap or
on the entire chain closed within the block, so $\sigma_e\le r$. A cycle
using an interblock arc must traverse at least two full chains and their
exit arcs, at cost at least $2r$. Two chains suffice. Thus $\Pi_r$ consists
exactly of the original blocks. Taking the discrete partition inside them
recovers the stated tree. The first gap is one, and the zero-cost components
are singletons. Consequently the packing defining $\rho$ is just the star
packing of \prop{prop:sep}.
\end{proof}

Combining this procedure with \thm{thm:main} gives the same time bound
with $R=\ceil{\widehat\mu}+1$ from the graph and target alone. The
optimization is exact within the specified family. Its approximation
ratio relative to unrestricted hierarchies is not established here.

\subsection{How many occupied endpoints are necessary?}\label{sec:lower}
The factor $\log(R+1)$ in \lem{lem:depth} arises in the choice of radius.
Could a better choice of cuts keep the number of occupied endpoints
linear in $R$? For a fixed partition into blocks the answer is negative,
even if the cuts are arbitrary.

\begin{proposition}[A lower bound for binary cuts]\label{prop:boundary}
For arbitrarily large $R$, there is a local problem with a permitted
completion for which every binary tree of cuts keeping blocks intact
and leaving acyclic selected arcs at each leaf has a region with
$\Omega(R\log(R+1))$ occupied endpoints on each side. Here the arcs at
a leaf are the remaining interblock arcs. Any selected arcs fixed in
advance count toward occupancy as in \lem{lem:depth}.
\end{proposition}
\begin{proof}
Take a sufficiently large multiple $N$ of three and set
$g=\lfloor(\log_{16}N)/2\rfloor$. We first construct a directed multigraph
on $N$ vertices with equal indegree and outdegree at each vertex, at most
16 each, and no directed cycle shorter than $g$. Every set of between
$N/3$ and $2N/3$ vertices will have at least $N/30$ entering arcs.

\step{Construction}
Superimpose 16 independent uniform permutations, keeping their arcs
distinct. For a fixed set $S$ of size $N/3\le s\le N/2$ let $Y$ be the
number of its vertices that one permutation $\pi$ maps into $S$. Then
\[
 \mathbb E\,2^Y=\sum_{A\subseteq S}\Pr[\pi(A)\subseteq S]
     \le (1+s/N)^s\le(3/2)^s .
\]
Indeed, sampling the images without replacement gives probability at
most $(s/N)^{|A|}$. Hence the probability that at most $s/8$ arcs of
this permutation leave $S$ is at most
$((3/2)2^{-7/8})^s<2^{-s/4}$.
For the union to have at most $s/8$ leaving arcs, all 16 permutations
must satisfy that bound. A union bound over all sets gives failure
probability at most $2^N2^{-4N/3}$. Balance gives the same guarantee for
entering arcs and complementary sets.

Write $(N)_j=N(N-1)\cdots(N-j+1)$. The expected sum of lengths of all
simple directed cycles shorter than $g$, including loops, is at most
$\sum_{1\le j<g}16^j\le\sqrt N$. Indeed a cycle of length $j$ has
$(N)_j$ possible ordered vertex lists with a distinguished start and
$16^j$ assignments of arcs to permutations. If permutation $i$ supplies
$j_i$ arcs, the probability of those prescribed arcs is
$\prod_i (N)_{j_i}^{-1}\le (N)_j^{-1}$. Distinguishing the start counts
the length of each cycle. By Markov's inequality we may meet the cut
bound and have total short-cycle length at most $2\sqrt N$ simultaneously.
Repeatedly delete a whole short cycle until none remains. This preserves
balance and removes at most $2\sqrt N$ arcs. Every balanced cut retains
at least $N/24-2\sqrt N\ge N/30$ arcs in each direction.

\step{Realization by a matching}
Make one block of 16 matched pairs per vertex. If its common degree is
$d_v$, assign the outgoing arcs bijectively to its first $d_v$ left
endpoints and the incoming arcs to its first $d_v$ right endpoints.
The $m$ surviving arcs give $m$ distinct red edges. Add only the blue
diagonals. All red edges together with the unused diagonals form the
unique target for $k=m$. At the root take this partition with no occupied
endpoints, set all interblock lengths to one and put $D=g$ and
$R=\ceil{m/g}$. The cycle and budget conditions hold. For large $N$ all
arcs are light, and $m=16N-O(\sqrt N)$ gives $R=\Theta(N/\log N)$.

\step{An unavoidable region}
If a region contains between $N/3$ and $2N/3$ blocks, its entering arcs
already occupy at least $N/30$ right endpoints. Otherwise, descending
from the root through a child with more than $2N/3$ blocks must end at
a leaf of that size. Indeed, a split of a larger region into two parts
of size less than $N/3$ is impossible. In this leaf take the first $N/3$
blocks in a topological order of the remaining arcs. No remaining arc
enters this prefix from the rest of the leaf. Thus every selected arc
entering the prefix either crosses the leaf boundary or was fixed in
advance. Its right endpoint is occupied in the leaf. There are again
at least $N/30$ such endpoints, and the left count is equal by balance.
Since $N=\Theta(R\log(R+1))$, the bound follows.
\end{proof}

The bound also applies to the lengths in \thm{thm:main}. Give each block
singleton children. At the root every cycle uses at least $g$ arcs, with
total capacity $m$ across the quotient. Each block has no internal cycles
and at most 16 outgoing arcs. Hence $\mu\le\max\{m/g,16\}$. For
$R_*=\ceil{\mu}+1$, the leaves in \lem{lem:depth} are acyclic by the
length threshold. Comparing the two bounds gives
$N=O(R_*\log(R_*+1))$, so $R_*=\Theta(N/\log N)$. This is tight for
endpoint counts. Other representations or partitions might still give
faster algorithms.

\subsection{What changes with binary weights?}\label{sec:weighted}
Consider the variant with nonnegative integer edge weights and prescribed
total weight $k$. Define the slice, first gap and packing parameter using
these weights in place of the red indicators.

\begin{proposition}[Binary weights]\label{prop:weighted}
With binary-encoded weights the decision problem is NP-hard even on
simple bipartite graphs with $C=2$ and $\mu(\TT_{\rm star},k)=1$.
\end{proposition}
\begin{proof}
Take a Subset Sum instance with positive items $a_1,\ldots,a_t$ and
$0<b\le\sum_i a_i$~\cite[problem 18]{Karp}. Put $L=1+\sum_i a_i$.
On the matched-pair labels $v_0,\ldots,v_t,u_1,\ldots,u_t$, include
zero-weight diagonals. At stage $i$ allow the direct arc $v_{i-1}\to v_i$
of weight zero or a detour $v_{i-1}\to u_i\to v_i$ of weights $a_i,0$.
Add the single return arc $v_t\to v_0$ of weight $L$.

Every nontrivial cycle uses the return arc, so a permutation uses at most
one such cycle. The attainable weights are precisely
$\{0\}\cup\{L+\sum_{i\in I}a_i:I\subseteq[t]\}$. Thus $a=0$, $d=L$ and
$k=L+b$ gives $C=2$. This proves the reduction. In the star quotient
the return arc bounds every fractional packing by one. Close the direct
path and the path taking all detours by the return arc, and complete each
cycle on the diagonal. Giving the second matching weight $b/\sum_i a_i$
and the first the remaining weight yields a point of $\XX_k$.
The same mixture of the two cycles packs one unit.
\end{proof}

Thus the polynomial bound on $B$ in \secname{sec:time} matters even for
small parameters. Bipartiteness has a separate role. Two disjoint
triangles with $X_e=1/2$ on every edge satisfy the degree equations
but have no perfect matching. Contracting a matched edge in a general
graph also leaves no fixed left and right roles for \secname{sec:visits}.

\subsection{Covering inputs by a fixed list of hierarchies}\label{sec:cover}
We now allow arbitrary arity in the question raised by \prop{prop:list}.
The pairs have fixed labels, and the list is chosen using only $n$ and
the positive integer $R$. Relabeling after seeing the graph is not
allowed. Let $F(n,R)$ be the minimum list size such that, for each YES
instance, some tree on the list admits lengths as in \thm{thm:budget}
preserving at least one target at every node. The lengths may even be
chosen with knowledge of that target. Thus $F$ measures only how many
trees are needed.

\begin{lemma}[Subtrees spanned by cycles]\label{lem:span}
For each permutation cycle $C$ of $T$, let $H_C$ be the minimal subtree
spanning its labels. A fixed point spans a single leaf. At every internal
node $U$,
\[
 h_U(T):=|\{C: U\in H_C\}|
 \le q_U(T)+\ell^U(T[U])/D_U .
\]
\end{lemma}
\begin{proof}
Removing $U$ from the tree separates its children and, when nonempty,
the exterior. A cycle counted on the left meets at least two of these
parts. If it meets the exterior, it contributes at least one to $q_U$.
Otherwise its projection, with steps inside children suppressed, is a
nonempty closed walk in $Q_U$ and has length at least $D_U$. Distinct
cycles use distinct original arcs, so the charges add.
\end{proof}

For a product of disjoint transpositions, write $a$ for the number
of pairs with just one endpoint in $U$ and $b$ for the number with
lowest common ancestor $U$. Then $a+b=h_U(T)\le R$. Hence at most
$a+2b\le2R$ labels arrive unpaired from all children combined, regardless
of their number. Mark the participating leaves and record a partial
pairing at each node. This gives the bound of \prop{prop:list} for
these permutations on a tree of arbitrary arity. The following count
uses the entire partition into cycles.

\begin{theorem}[Size of a fixed list]\label{thm:cover}
For $1\le p\le\floor{n/2}$,
\[
 8^{-n}(p/R)^{n-p}\le F(n,R)
 \le\sum_{j=1}^n\binom nj\ceil{j/R}^{\,n-j}.
\]
The lower bound already holds for instances with a unique target at
$k=\floor{n/2}$. As $x=n/R\to\infty$,
\[
 \log F(n,R)=n\log x-n\log\log x+O(n).
\]
\end{theorem}
\begin{proof}
\step{Partitions on a fixed tree}
Consider partitions into $p$ cycle supports, including singletons, with
$h_U\le R$ at each internal node. At every vertex of the tree at most $R$
spanning subtrees meet, since just one subtree contains each leaf.
Process the subtrees in order of nondecreasing depth of their topmost
vertices. If an earlier subtree meets the current one, it contains the
topmost vertex of the current subtree. Indeed both topmost vertices lie
on the path from a common vertex to the root. At most $R-1$ earlier
subtrees can therefore meet the current one. With $2R$ colors, there
are at least $R^p$ colorings in which intersecting subtrees receive
different colors.

Record the color of each leaf. For each nonempty color class, prune the
tree to these leaves and suppress vertices with one child. A class of
$s$ leaves gives at most $2s-2$ edges. The subtrees spanning the parts
of that color remain vertex-disjoint, since paths in the pruned tree
use only retained vertices of the original paths. Mark precisely the
edges used by these subtrees. The leaf sets of the components of marked
edges, including isolated leaves, recover the parts. There are at most
$2n$ edge bits across all colors. Dividing the number of encodings by
the number of colorings gives at most
\[
                   (2R)^n 2^{2n}/R^p=8^n R^{n-p}
\]
partitions per tree.

\step{Lower bound}
Place the first $p$ labels in distinct parts. Assigning each remaining
label to one of them gives $p^{n-p}$ distinct partitions. Make each part
a cycle, using only the blue diagonal and the arcs of the nontrivial
cycles. There are at most $p$ nontrivial cycles and at least $n-p$
nondiagonal arcs. Color exactly $\floor{n/2}$ of those arcs red, at least
one in each cycle. Each cycle must be taken in full or omitted. The
diagonal is the unique minimum, and taking all cycles is the unique
target. The partition count and \lem{lem:span} give the bound.

\step{Upper bound}
Choose $j$ representatives and group them in label order into batches
of at most $R$, filling each except possibly the last. Try all assignments
of the remaining labels to the $\ceil{j/R}$ groups. Use the groups as
children of the root and the labels as their children, suppressing unary
nodes. For any given permutation, one trial has one representative per
cycle and assigns every other label to its representative's group.
Each group then contains at most $R$ cycles. Put $D_U=1$. Give all
intergroup arcs length one. Within a group, give length zero to the
arcs of its nontrivial permutation cycles except for one arc per cycle.
Give every other arc length one. The zero-length arcs form disjoint paths.
No target arc joins groups, and each group spends at most $R$. With a
single group, use its rule at the root.

\step{Asymptotics}
Use natural logarithms and take $p=\floor{n/\log x}$ in the lower bound.
For large $x$, $p/R\ge x/(2\log x)$ and $p\log x\le n$. For the upper
bound, if $j>R$ and $y=j/n$, then
\[
 \ceil{j/R}^{1-y}\le (2xy)^{1-y}
 \le 2x\, y e^{-y\log x}e^{-y\log y}
 \le \frac{2e^{1/e}x}{e\log x}.
\]
Here $-y\log y\le1/e$ and $z e^{-z}\le1/e$ for $z\ge0$.
For $j\le R$ the base is one. Summing the binomial coefficients gives
the stated estimate.
\end{proof}

\subsection{The linear budget threshold}\label{sec:quarter}
For fixed $R$, \thm{thm:cover} rules out even $2^{O(n)}$ trees.
At linear budgets the leading constant in \prop{prop:all} reappears,
although we now require only one target per input.

\begin{theorem}[Linear budgets]\label{thm:quarter}
For even $n$ and $t=n/4-R>0$, $F(n,R)\ge\exp(t^2/(8n))$.
Conversely, one can deterministically list $n^{O(1)}$ binary hierarchies
with graph-independent length rules in polynomial time such that
every permutation is preserved by some member at budget
$n/4+O(\sqrt n)$.
\end{theorem}
\begin{proof}
\step{Lower bound}
Pair all labels uniformly at random. Add to the blue diagonal a two-cycle
on each pair with one red arc and one blue arc. The unique target at
$k=n/2$ takes all transpositions. Fix a tree and choose $U$ as in
\prop{prop:all}, so every child and the exterior have size at most $n/2$.
Let $X=h_U(T)$ count pairs joining different parts. Each label has
probability at least $n/(2(n-1))$ of being paired outside its part.
Thus $\mathbb E X\ge n/4$.

Expose a uniform ordering from left to right, pairing consecutive
positions. Two possible values at the next position give conditional
sample spaces coupled by swapping those values. This changes at most
two pairs. The conditional-expectation martingale has differences
bounded in absolute value by two. Azuma's inequality gives
$\Pr[X\le R]\le e^{-t^2/(8n)}$. Apply \lem{lem:span} and a union bound
over the list.

\step{Orders for the upper bound}
Use the prefix trees and lengths of \prop{prop:one}. For any order, the
consumption at a prefix $P$ is at most $q_P(T)+1$. Put
$Q=2^{\ceil{\log_2 n}}$, identify the labels with distinct elements of
$\mathbb F_Q$, and enumerate all $Q^8$ polynomials of degree at most
seven. Sort the evaluations $z_i$ in a fixed ordering of the field
identified with $0,\ldots,Q-1$, breaking ties by label. This is a
polynomial-time construction. Even exhaustive search for a degree
$\log_2 Q$ irreducible binary polynomial takes polynomial time.
Interpolation makes the evaluations on any at most eight labels
independent and uniform for a random polynomial from this list.

Fix $T$. For $0\le a\le Q$ let $S_a=\{i:z_i<a\}$, $X_a=q_{S_a}(T)$
and $Y_a=X_a-\mathbb E X_a$. Each nonloop arc leaves $S_a$ with
probability $(a/Q)(1-a/Q)$, so $\mathbb E X_a\le n/4$.

\step{Fourth moments}
For $0\le a<b\le Q$ and $\delta=(b-a)/Q$, we have
\[
 \mathbb E|Y_b-Y_a|^4=O(n\delta+n^2\delta^2).
\]
The change in the crossing indicator of an arc vanishes unless at least
one endpoint falls in $[a,b)$. After centering, its absolute value is at
most two and has expectation $O(\delta)$. In a product of four centered
changes, join arc occurrences that share an endpoint, including repeated
arcs. The product involves at most eight labels. Expectations factor over
the connected components, so an isolated occurrence gives zero. An arc
shares endpoints with at most two other permutation arcs. Hence there
are $O(n)$ connected quadruples and $O(n^2)$ quadruples consisting of two
pairs. Bounding one factor per component in expectation and the others
by two proves the estimate.

\step{All prefixes}
Divide $[0,Q)$ into $2^j$ equal intervals and let $M_j$ be the largest
$|Y_b-Y_a|$ across their endpoints. Bounding the fourth power of the
maximum by the sum of fourth powers gives
$\mathbb E M_j=O((n+n^2 2^{-j})^{1/4})$. Each $[0,a)$ is a disjoint
union of at most one interval at each level. Since $Y_0=0$,
\[
 \mathbb E\max_a |Y_a|
 \le\sum_{j=0}^{\log_2 Q}\mathbb E M_j
 =O(n^{1/4}\log n+\sqrt n)=O(\sqrt n).
\]
To include prefixes splitting a tie, put $B_u=|\{i:z_i=u\}|$.
Pairwise independence and Jensen's inequality give
\[
 \mathbb E\!\left[\sum_u B_u^2\right]=n+\frac{n(n-1)}Q\le2n,\qquad
 \mathbb E\!\left[\max_u B_u\right]
 \le\sqrt{\mathbb E\!\left[\sum_u B_u^2\right]}\le\sqrt{2n}.
\]
Adding a label increases the outgoing count by at most one. Thus the
expected maximum over all prefixes is at most $n/4+O(\sqrt n)$.
Some listed order attains this bound for the fixed $T$.
\end{proof}

\subsection{Choosing lengths on a fixed star}\label{sec:star}
On the star hierarchy, let $R_{\rm star}$ be the minimum normalized
consumption over all targets and all admissible lengths on a YES instance.
This differs from $\mu(\TT_{\rm star},k)$, which protects the whole
fractional slice. If $c(T)$ counts nontrivial permutation cycles, then
\[
                     R_{\rm star}=\min_{T:\,w(T)=k} c(T).
\]
The lower bound follows from \lem{lem:span}. For the upper bound,
assign length one to one arc per nontrivial cycle and to all unused arcs,
and zero to the other arcs, with threshold one.

\begin{theorem}[A gap on the star]\label{thm:star}
For every fixed $0<\eta<1$, it is NP-hard to distinguish $R_{\rm star}=1$
from $R_{\rm star}>n^{1-\eta}$. This holds for $k=n/2$, minimum zero,
maximum $n$ and at least $\binom{n/2}{n/4}$ targets. The same instances
admit an explicit hierarchy of height two preserving a target at budget one.
\end{theorem}
\begin{proof}
Reduce from Directed Hamiltonian Circuit~\cite[problem 9]{Karp}.
Let $H$ be a loopless digraph on $m\ge2$ vertices with a distinguished
vertex $s$. Fix an integer $L\ge2$. In each of $L$ layers, indexed modulo
$L$, replace each vertex $v$ by two labels $v_i^-,v_i^+$. Call these two
labels a unit. Add $Lm$ spare units, with no connections to other units.
There are $n=4Lm$ labels. Use the blue diagonal and red arcs in both
directions within every unit. For each arc $u\to v$ of $H$ and each $i$,
add the red arc
\[
 u_i^+\longrightarrow
 \begin{cases}
 v_i^- & u\ne s,\\
 v_{i+1}^- & u=s .
 \end{cases}
\]
There are no other edges. Any $Lm$ of the $2Lm$ units can use their
two-cycles, with all remaining labels fixed, giving the asserted number
of targets. Using none or all gives the two extremes.
Every nontrivial cycle visits whole units, since the only nondiagonal
arc out of a minus label leads to its plus label and the only one entering
the plus label comes from that minus label. Each visited unit costs two.

If $H$ has a Hamiltonian cycle, follow it around all layers, advancing
to the next layer at $s$. This gives a single cycle on all $Lm$ nonspare
units. If $H$ has no Hamiltonian cycle, a simple cycle changing layers
must visit every layer exactly once, as each layer has just one possible
exit label $s_i^+$. At most one such cycle can occur in a permutation.
It misses at least one unit per layer. Otherwise the segment from the
entry $v_i^-$ to $s_i^+$ in a fully visited layer would project to a
Hamiltonian path closed by the original arc $s\to v$.

If $a$ nontrivial cycles lie wholly within individual layers, at least
$L-a$ layers have no such cycle. Each of those layers misses a unit,
also when there is no cycle changing layers. To reach $Lm$ visited
units, at least $L-a$ spare two-cycles are necessary. Hence every target
has at least $L$ nontrivial cycles. Taking $L=m^b$ for a fixed integer
$b>(1-\eta)/\eta$ gives $L>n^{1-\eta}$ for sufficiently large $m$.
The construction is polynomial in $m$ for fixed $\eta$.

Finally, give the root one child per unit, each with two singleton
children. Give interunit arcs length one, and the two arcs in each
unit lengths zero and one. With threshold one the targets using any
$Lm$ private two-cycles all satisfy budget one.
\end{proof}

In particular, suppose a polynomial-time procedure listed polynomially
many length assignments on the star and guaranteed that whenever
$R_{\rm star}=1$, some assignment preserved a target at a fixed constant
budget $B_0$. Choosing a fixed $L>B_0$ in the reduction and testing the
list by \thm{thm:budget} would give $\mathrm P=\mathrm{NP}$. This
obstruction applies to the prescribed star. The construction explicitly
allows a different hierarchy to succeed.

\subsection{Open questions}
Can we find a hierarchy of bounded $\mu$ efficiently whenever one exists?
Can we construct, in deterministic polynomial time from the graph and
target count, a polynomial list of hierarchies with lengths such that
on each YES instance some member preserves a common target at every
level with $R=O(1)$? Different members may lose different targets.

\section*{Use of AI}
\mbox{ChatGPT 6.3 Astra(max)} was used extensively to develop the arguments and running-time
analysis, prepare the manuscript, and produce the Lean formalizations
and Python checks described below. \mbox{Gemini Neon(high)} provided a
cross-review of an earlier draft. The additions in
Sections~\ref{sec:threshold}--\ref{sec:weighted} postdate that review. In a later
exchange Gemini suggested the transposition argument extending the
obstruction in \prop{prop:list} to arbitrary arity and reviewed the
supplementary note underlying Sections~\ref{sec:cover}--\ref{sec:star}.

\appendix
\section{Checking fixed lengths and implementations}\label{sec:checks}

\subsection{Budget certification by assignment}
For prescribed lengths satisfying the cycle condition, one can find
a sufficient budget using only integer-weight assignment and rational
arithmetic. At a node $U$, put $g_e=D_U$ for an arc leaving $U$,
$g_e=\ell^U_e$ for an interchild arc, and $g_e=0$ elsewhere.
A safe integer budget at this node is
\[
              \max\left\{1,\left\lceil
              \frac{1}{D_U}\max_{X\in\XX_k}g\cdot X\right\rceil\right\}.
\]
Use the maximum across nodes. This computes a bound for the given
lengths. The LP in \secname{sec:dual} optimizes the lengths themselves.

By bipartite matching integrality, the image of all fractional perfect
matchings under $(c,g)$ is the convex hull of $(c(T),g(T))$ over
perfect matchings $T$. We need the upper boundary at horizontal
coordinate $B$. Obtain its leftmost and rightmost points by minimizing
and maximizing $c$, breaking ties by maximum $g$. Integer weights
implement both tie breaks by multiplying the primary objective by
$1+n\max_e g_e$. Reject if $B$ is outside the horizontal range,
and return the upper value directly at an endpoint.

Given upper boundary points $(u,v)$ and $(u',v')$ with $u<B<u'$,
solve the assignment problem with objective
\[
                  \max_T\ (u'-u)g(T)-(v'-v)c(T).
\]
If the maximum equals the value at either endpoint, interpolate along
the segment. Otherwise the maximizing point is strictly above the
line and strictly between the endpoint abscissae by concavity of
the upper boundary. Return its value if its abscissa is $B$. Otherwise
replace the endpoint on the same side of $B$ as the new point.
The horizontal span decreases by at least one each time, since every
integral matching has reduced cost in $\{0,\ldots,n\}$. This takes
$O(n+1)$ assignments per node.

\subsection{Scope of the checks}
The paper's proofs stand independently of the checks. We used
Lean~4.23.0 with mathlib v4.23.0 to check 110 lemmas and theorems
across eleven modules. The checked statements include the cut
inequalities under their distance hypotheses, the restoration of
the cost polynomials for a fixed tuple, and composition with descendant
predicates. In the formalization of the recursive search, the local
leaf is specified by the existence of a completion. The full link
from this specification to the computation with shared states, the LP
and distance constructions, bit complexity, width comparisons and
executable implementations are outside that formalization. It also
excludes the results of \secname{sec:limits}.

The Python implementation of the hierarchical search uses the fixed-length
certification above. It does not optimize the lengths or the supplied
hierarchy. The checks below use exhaustive enumeration for small
instances and separate tests of the constituent operations.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Check & Cases\\
\midrule
All graphs on $0$ through $3$ pairs, for every $k$ & 78,982\\
Additional graph and target queries for the hierarchy & 200\\
Attainable costs under supplied hierarchical constraints & 1,664\\
Upper boundary for a fixed linear objective & 1,094\\
Local cost supports with external endpoints & 4,119\\
Orders in \prop{prop:one} for all permutations on $1$ through $8$ labels & 46,233\\
\bottomrule
\end{tabular}
\end{center}
The first row comprises all $19{,}768$ graphs with each potential edge
absent, blue or red. We compared existence and checked returned
witnesses against exhaustive search. The first-gap implementation was
also checked on this first row and on $2{,}089$ additional queries.
The rows can share inputs. In the family of \prop{prop:sep}, for $r=6$
we enumerated $5{,}296$ perfect matchings. The $120$ with exactly
$15$ red edges collectively use all $108$ edges.

The supplementary checks recover the blocks of \prop{prop:sep} at
$r=6,8,10,12$ and compare the threshold recurrence with exhaustive
enumeration on 420 instances with synthetic split scores. They also
test the final cut argument on 135 small directed multigraphs and
the weighted reduction on $1{,}364$ item lists with $15{,}930$ positive
targets. These tests cover neither the LP optimizer nor the asymptotic
probabilistic construction.

We tested the inequality in \lem{lem:span} on 20,160 permutation/tree
pairs on seven labels and the representative construction of
\thm{thm:cover} in 40,318 cases. For \thm{thm:star} we tested all
loopless simple digraphs on two through four vertices with two or three
layers, giving 8,328 cases. For 68 of them we also enumerated the
perfect matchings of the expanded bipartite graph directly.
These are finite consistency checks.

\end{document}